\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref,tikz}
\definecolor{ink}{RGB}{19,61,92}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Single-edge sensitivity of OR powers with all multichromatic numbers fixed},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}\newtheorem{corollary}{Corollary}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\cc}{\chi_f}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Single-edge sensitivity of OR powers with\\[4pt] all multichromatic numbers fixed\par}
\vspace{8pt}
{\large Atsuo Sadahiro}\par
\end{center}
\begin{abstract}
For each fixed $n\ge2$, deleting one edge while preserving all multiple
chromatic numbers can lower the chromatic number of the OR power by
$(n-o(1))q^{n-1}$, where $q$ is the base chromatic number. This is
sharp to leading order. We use complements of odd cycles and a
disjointness graph on labelled covers to approach the full cost of
one slice in a mixed product. For squares and cubes finite partners
attain the mixed bound, giving deficits of order $1$ and $q$ from $2q$ and $3q^2$, respectively.
We also determine the minimum order for a positive square drop.
\end{abstract}
\sect{What can a single edge change?}
Graphs are finite, simple and nonempty. The OR product $G\vee H$ joins
two tuples if they are adjacent in at least one coordinate. Put
$N_n(G)=\chi(G^{\vee n})$. Every independent set projects to independent
sets, so it can be enlarged to their product. A cover by such products
gives a coloring by choosing the first product containing each tuple.
We call an independent set a cell and a product of two cells a rectangle.

The $b$-fold chromatic number $\chi_b$ is the minimum palette size when
each vertex receives $b$ colors and neighbors receive disjoint sets
\cite{Stahl}. Call $(G,e)$ admissible if $e$ is an edge and
$\chi_b(G)=\chi_b(G-e)$ for every positive integer $b$. Define
\[
 \Delta_n(G,e)=N_n(G)-N_n(G-e),\quad
 D_n(q)=\max_{\substack{(G,e)\ \mathrm{admissible}\\\chi(G)=q}}\Delta_n(G,e).
\]
For $q\ge2$ the maximum exists by integrality and the bound $q^n$.
A disjoint union of a $q$-clique and an isolated edge shows nonemptiness.

\begin{theorem}\label{main}
For every fixed $n\ge2$,
\[
  \lim_{q\to\infty}\frac{D_n(q)}{q^{n-1}}=n,\qquad
  D_n(q)\le q^n-(q-1)^n \quad(q\ge2).
\]
For squares and cubes the deficits satisfy
\[
 2q-D_2(q)=\Theta(1),\qquad 3q^2-D_3(q)=\Theta(q).
\]
The minimum order of an admissible graph with a positive square
drop is seven.
\end{theorem}
Sections 2--6 prove the general result. Sections 7--11 give the
minimum example and the square bounds. Sections 12--16 treat cubes.
\newpage
\sect{Products, joins and the universal bound}
Use $+$ for join, $\sqcup$ for disjoint union and $k\cdot G$ for
the join of $k$ copies of $G$. In a join every two vertices from
distinct summands are adjacent. Each cell stays in one summand, so
$\chi_b$ adds. In an OR product of joins, a rectangle stays in one
ordered tuple of summands. Thus the chromatic number is the sum
of the product costs over these tuples. In a disjoint union $\chi_b$
takes the maximum. To reuse colors in a product one must also
coordinate the projected cells in the other factors.

\paragraph{An upper bound without admissibility.}
Fix a proper $q$-coloring of $G$, and let $S$ be the color class of
one endpoint of $e$. On tuples avoiding $S$ keep an optimal coloring
of $(G-e)^{\vee n}$ restricted to those tuples. All edges there are
unchanged. On the other tuples use fresh colors indexed by the
ordered lists of base colors. At least one coordinate has the color
of $S$, giving at most $q^n-(q-1)^n$ fresh colors. This proves
the upper bound in Theorem~\ref{main}.

\paragraph{Coloring invariants.}
A homomorphism $G\to H$ pulls back colorings, multiple colorings and
product covers. Maps in both directions therefore give equality of all
these invariants. Admissibility also preserves $\cc=\inf_b\chi_b/b$,
hence the limit of $N_n^{1/n}$ by \cite[Corollary 3.4.3]{SU}. In the
lexicographic product $\chi(G[H])=\chi_{\chi(H)}(G)$ \cite{GS}, since
the colors on each fiber form a palette disjoint from those of adjacent
fibers. Thus even all lexicographic power chromatic numbers agree.

Write $C=C_5$ with edges between consecutive residues modulo five.
Then $\chi_b(C)=\lceil5b/2\rceil$. Each cell has at most two vertices,
and a two-fold coloring uses the five chords. For odd $b$ add a proper
three-coloring to copies of that two-fold coloring. Also $N_2(C)=8$.
Five rows each need three rectangles, each serving at most two rows.
The following eight suffice, where $ij$ denotes the pair $\{i,j\}$:
\[
02\times03,\ 02\times14,\ 03\times14,\ 03\times24,\quad
13\times03,\ 14\times13,\ 14\times24,\ 24\times02.
\]

\paragraph{Related work.} For fixed graphs, OR powers occur in broadcasting with side
information \cite{Alon}, and their limiting chromatic root is
classical \cite{SU}. Here the exponent is fixed and the base
chromatic number grows. Chromatic edge stability \cite{BKM}
asks how many deletions lower the base chromatic number. We require
every base multiple chromatic number to stay fixed. Section 4 uses
the distinction between stars and other intersecting color classes
studied for Kneser graphs in \cite{KK}. Our vertices are bounded-size
covers of a prescribed incidence system, and the proof uses the
overlap of point lists.
\newpage
\sect{A limit formula from mixed products}
Fix $n\ge2$. For an admissible $(A,e)$ and an arbitrary graph $B$ put
\[
 d_n(A,e;B)=\chi(A\vee B^{\vee(n-1)})-
             \chi((A-e)\vee B^{\vee(n-1)}),\qquad
 \rho_n=\sup_{A,e,B}\frac{d_n(A,e;B)}{\chi(B)^{n-1}}.
\]
In this supremum $A$ and $B$ may have different chromatic numbers.
Removing the first-coordinate slice at one endpoint and restoring it
with fresh colors costs at most $N_{n-1}(B)$. Hence $0\le\rho_n\le1$.

\begin{theorem}\label{limit}
For every fixed $n\ge2$,
$\displaystyle\lim_{q\to\infty} D_n(q)/q^{n-1}=n\rho_n$.
\end{theorem}
\begin{proof}
For the lower bound fix $A,e,B$, put $a=\chi(A)$ and $b=\chi(B)$.
From $q\ge a$ form the join of $A$, $m=\lfloor(q-a)/b\rfloor$
copies of $B$ and $q-a-mb$ singletons. Admissibility is preserved.
Tuples with one $A$ and $n-1$ copies of $B$ contribute
$n m^{n-1}d_n(A,e;B)$ to the drop. Divide by $q^{n-1}$ and take the
lower limit, then take the supremum over the fixed data.

For the reverse bound fix an admissible $(G,e)$ with $\chi(G)=q$ and
write $H=G-e$. Let $c_j$ be the OR product cost of $j$ copies of $G$
and $n-j$ copies of $H$, allowing an empty group of factors. Define
\[
 f(s)=\sum_{j=0}^n\binom nj s^j(1-s)^{n-j} c_j .
\]
Differentiating and collecting terms gives
\[
 \frac{f'(s)}n=\sum_{j=0}^{n-1}\binom{n-1}j
 s^j(1-s)^{n-1-j}(c_{j+1}-c_j).
\]
For $s=u/v$ in $[0,1]$, take $B_s$ to be the join of $u$ copies of $G$
and $v-u$ copies of $H$. Its chromatic number is $vq$. Expanding the
$n-1$ partner coordinates by summands makes the last sum exactly
$d_n(G,e;B_s)/v^{n-1}$. It is at most $\rho_n q^{n-1}$.
Continuity extends the bound to all $s$. Integration gives
$\Delta_n(G,e)=f(1)-f(0)\le n\rho_n q^{n-1}$.
\end{proof}
\newpage
\sect{A graph built from covers}
Our goal is to prove $\rho_n=1$ for every fixed $n$. The argument is
independent of the cubic certificates. We need a graph whose
chromatic number is large relative to the cost of its mixed product.

\begin{lemma}\label{labels}
Let $N$ points have a finite collection of labelled subsets, allowing
repetitions. Each label covers at most $a$ points. Let $M$ be a positive integer.
Suppose each point belongs to at least $M+1$ labels, the union of
the label lists of any two distinct points has size at least $3M/2$,
and $M\ge4N^2a^2$.
Form the graph on covers using at most $N$ labels, with two covers
adjacent when their label sets are disjoint. Its chromatic number
exceeds $M$.
\end{lemma}
\begin{proof}
Suppose the covers have a coloring with at most $M$ colors.
Each nonempty class is an intersecting family. For every class
with a common label, forbid one such label. Let $r$ count nonempty
classes having no common label. At most $M-r$ labels were forbidden.
Every available list has size at least $r+1$. For any two distinct
points the available lists together contain at least $M/2+r$ distinct
labels. The larger list thus has size at least $M/4$. Independently for each point choose
a uniformly random available label containing it. The union of the
choices is a vertex. It cannot belong to any of the classes for
which a label was forbidden.

In each remaining nonempty class fix a member $S$. For each $x\in S$
fix a member $S_x$ missing $x$. Any member must meet $S$, say at $x$,
and must also contain some $y\in S_x$. This gives at most $N^2$
possible pairs of distinct labels. For a specified pair, the chance
that both labels occur is at most $4a^2/((r+1)M)$. Indeed they must
be chosen by distinct points, with at most $a$ possibilities for
each point. Independence and the two list bounds give the estimate
even when the lists overlap. A union bound over pairs and classes
bounds the probability of receiving any color by
\[
 \frac{4rN^2a^2}{(r+1)M}\le\frac r{r+1}<1,
\]
a contradiction.
\end{proof}

\paragraph{Use as a mixed cover.}
If the points are vertices of a graph $T$ and each labelled subset
is independent, then the graph $U$ of the lemma has
$\chi(U\vee T)$ bounded by the number of labels. For each label take all
covers containing it on the left and its subset on the right.
This works also on any induced subgraph of $U$. By deleting vertices
one at a time we may therefore impose $\chi(U)=M+1$ exactly, since
one deletion lowers the chromatic number by at most one.
\newpage
\sect{Partners from complements of odd cycles}
Fix $h=n-1\ge1$ and an integer $k\ge14h$. Put
\[
 d=2k+1,\quad B=\overline{C_d},\quad T=B^{\vee h},\quad
 N=d^h,\quad a=2^h,\quad t=\chi(T).
\]
The graph $B$ has chromatic number $k+1$ by pairing consecutive
vertices and has a clique of size $k$ on alternate vertices.
The maximal cells of $T$ are the $N$ boxes of consecutive pairs
in the cyclic coordinates. Each has size $a$, and each point belongs
to $a$ boxes. Translations act regularly on boxes.

Counting slices along a cyclic coordinate gives
$2N_j(B)\ge dN_{j-1}(B)$ for $j\ge2$, since each rectangle meets
at most two slices. Starting from $N_1(B)=k+1$ gives
\[
 (d/2)^{h-1}(k+1)\le t\le(k+1)^h,\qquad
 at-N\ge d^{h-1}.
\]
This strict excess over the volume bound is essential.

\paragraph{Uniform palettes.}
Write $L(G)=\chi(G\vee T)$. In any optimal cover enlarge the right
cells to boxes. Taking all $N$ translations on the right, on distinct
joined copies of $G$, gives an optimal cover of $(N\cdot G)\vee T$
in which every box occurs $L(G)$ times. Thus two such uniform
palettes can be aligned whenever the smaller multiplicity fits.
One simply appends left cells from the disjoint component at matching
boxes. The same palette can serve several disjoint components.

Put $s=4a^2N$ and $M=Ns$. A clique of size $M$ has an optimal
uniform palette with each box repeated $st$ times. Use these occurrences
as distinct labels. Each point has $ast>M$ labels. Two distinct points
lie together in at most $a/2$ boxes: in a coordinate where they differ
at most one consecutive pair contains both. Thus the union of their
lists has size at least $3ast/2>3M/2$.
Lemma~\ref{labels} and its induced subgraph observation provide $U$
with $\chi(U)=M+1$ covered against $T$ by exactly this palette,
allowing unused slots.

In the other direction the pentagon $C$ satisfies $L(C)\ge3k^h$
by restricting $T$ to a clique. Hence
\[
 9L(C)\ge27k^h\ge25t,
\]
since $(k/(k+1))^h\ge1-h/(k+1)>25/27$.
\newpage
\sect{Proof of the general asymptotic formula}
\begin{theorem}\label{all}
For each fixed $n\ge2$ we have $\rho_n=1$ and
\[
 0\le nq^{n-1}-D_n(q)=O_n\bigl(q^{n-1-1/(2n-1)}\bigr).
\]
\end{theorem}
\begin{proof}
Use Section 5, write $J=(9N)\cdot C$, and form
\[
 X=K_M+J+K_2,\quad Y=U+J+K_1,\quad Z=K_{M+24N+2},
 \qquad A=X\sqcup Y\sqcup Z.
\]
Delete the edge $e$ inside the displayed $K_2$ of $X$. The ordinary chromatic number of
both $X$ and $Y$ is $c=M+27N+2$. For $b\ge2$ we have
$\chi_b(C)=\lceil5b/2\rceil\le8b/3$, so $\chi_b(X)\le\chi_b(Z)$.
A component attaining or exceeding the demand of $X$ is therefore
unchanged for every $b$. This proves admissibility.

The $X$ block forces $L(A)\ge Mt+9NL(C)+2t$.
After deletion use the optimal palettes of $K_M$, $J$ and the final
independent pair, with costs $Mt,9NL(C),t$. For $Y$ use the first
palette for $U$, copy the middle palette, and share the last with
its singleton. For $Z$, cover $M$ vertices with the first palette
and one with the last. The middle palette has $9L(C)$ slots per
box, enough for a uniform cover of $K_{25N}$ with $25t$ slots per
box. Restrict to the remaining $24N+1$ vertices. All unions across
components preserve independence. Thus the drop is at least $t$,
and restoring a slice gives equality. In particular
\[
 1\ge\rho_n\ge\frac{t}{(k+1)^h}\ge
 \left(1-\frac1{2(k+1)}\right)^{h-1}.
\]
Let $k$ grow and apply Theorem~\ref{limit}. For the rate, $c=O_h(k^{2h})$. For $q\ge c$ the
join construction of Theorem~\ref{limit} gives
\[
 D_n(q)\ge nt\left\lfloor\frac{q-c}{k+1}\right\rfloor^h .
\]
Take $k=\lfloor q^{1/(2h+1)}\rfloor$ for sufficiently large $q$.
Then $k\ge14h$ and $c<q$ eventually. Dividing by $nq^h$ gives
a lower bound of $(1-1/(2(k+1)))^{h-1}(1-(c+k+1)/q)^h$
for large $q$. The relative loss is $O_h(1/k+(c+k+1)/q)$.
\end{proof}
The argument establishes a supremum. For $n\ge4$ it leaves open
whether a single finite pair and partner attain it.
\newpage
\sect{A minimum example on seven vertices}
The pentagon square in Section 2 provides the starting point.
We exhibit a drop from fifteen to fourteen without changing
any multiple chromatic number.

\paragraph{Seven vertices.}
On $0,\ldots,6$ let $A$ have as nonedges the consecutive pairs of the
path $0,1,\ldots,6$ and the pair $04$. Delete $e=06$.
\begin{center}
\begin{tikzpicture}[scale=.84]
\foreach \i in {0,...,6}{\node[circle,draw=ink,inner sep=2pt,minimum size=6mm] (v\i) at (1.35*\i,0) {\i};}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6}{\draw[ink,thick](v\i)--(v\j);}
\draw[ink,thick](v0)to[bend left=24](v4);
\draw[dashed,very thick](v0)to[bend right=17](v6);
\end{tikzpicture}

\small Solid lines are nonedges of $A$. Deleting $06$ adds the dashed nonedge.
\end{center}
Vertex 5 can be mapped to 6 fixing all others. The resulting induced
graph is a pentagon joined to one universal vertex. In a join all possible
edges between summands are present. A cell stays in one summand, so
$\chi_b$ adds, and each rectangle stays in one ordered pair of summands.
Consequently $\chi_b(A)=\lceil7b/2\rceil$ and $N_2(A)=8+3+3+1=15$.

The complement of $A-e$ has no triangle, so the two-point cell bound
keeps $\chi_b$ unchanged and gives $N_2\ge7\cdot4/2=14$.
Put $B_i=\{i,i+1\}$ modulo seven. Use $B_i\times B_{2i+t}$ for
$t=0,4$ and all $i$. In row $i$ the right pairs start at offsets
$0,4,5,2$ from $2i$ and cover the cycle. Hence $N_2(A-e)=14$.

\paragraph{Why the edge matters.}
Before deletion the homomorphisms identify the product cost with
that of a join. Afterwards the cell size bound still forces the same
multiple coloring costs, but the cycle of seven nonedges permits a
more efficient rectangle cover. The next section rules out any
smaller example.
\newpage
\sect{Why six vertices cannot suffice}
\begin{lemma}
Every nonempty graph on at most six vertices is homomorphically
equivalent to a clique, a pentagon, or the join of a pentagon with
one vertex.
\end{lemma}
\begin{proof}
First suppose there is no induced pentagon. If $\chi>\omega$,
choose an induced subgraph minimal with that property and write $r$ for
its chromatic number. Removing any vertex lowers $r$ by minimality,
so its minimum degree is at least $r-1$. For $r=3$ the subgraph is
triangle-free and nonbipartite. A shortest odd cycle is an induced
pentagon. Values below three are impossible.

For $r\ge4$ the complement has maximum degree at most two. Its components
are paths or cycles, with no five-cycle because the pentagon is
self-complementary. For a path or even cycle on $s$ vertices the
minimum number of cliques covering the vertices and the independence
number both equal $\lceil s/2\rceil$, by alternating vertices and
pairing consecutive ones. A triangle gives one for both. These cases
exhaust components through order six. Adding over components contradicts
$\chi>\omega$ in the original subgraph. Thus $\chi=\omega$, yielding
maps to and from a clique.

A pentagon by itself is already on the list. Suppose there is an induced
pentagon and one extra vertex. If that vertex is
universal we obtain the join. Otherwise give a nonneighbor its own
color and two-color the path on the other four cycle vertices.
The sixth vertex shares the singleton color. If its neighborhood
contains an edge, a triangle gives equivalence to $K_3$. Otherwise
its neighbors on the cycle form an independent set of size at most
two and have a common neighbor there. Map the sixth vertex to that
common neighbor. The empty neighborhood allows any image.
\end{proof}
The listed types have distinct fractional chromatic numbers, namely the
positive integers, $5/2$ and $7/2$. Thus already equality of fractional
chromatic numbers forces equality of every OR-power chromatic number
for two such graphs. This proves the minimality claim.

\paragraph{A useful comparison.}
For arbitrary graphs, each row of a product cover requires $\chi(H)$
rectangles and adjacent rows must use disjoint rectangle indices. Thus
\[
 \chi_{\chi(H)}(G)\le\chi(G\vee H)\le\chi(G)\chi(H).
\]
The next construction keeps the two bounds at eight and nine and
attains each endpoint by changing one edge.
\newpage
\sect{A mixed product with a pentagon}
Build $P$ from a six-cycle $0,\ldots,5$ by adjoining $6,7,8$,
each adjacent just to the opposite pair $i,i+3$ for $i=0,1,2$,
respectively. This is the Petersen graph minus a vertex. Indeed it is
the disjointness graph on the following pairs in vertex order:
\[
03,\ 14,\ 23,\ 04,\ 13,\ 24,\ 12,\ 02,\ 01 .
\]
\begin{center}
\begin{tikzpicture}[scale=.88]
\foreach \i in {0,...,5}{\node[circle,draw=ink,thick,minimum size=6mm,inner sep=1pt] (v\i) at ({150-60*\i}:1.82) {\i};}
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/0}{\draw[ink,thick](v\i)--(v\j);}
\draw[very thick,dashed](v0)--(v1);
\foreach \i/\j/\k/\pos in {0/3/6/0.29,1/4/7/0.29,2/5/8/0.29}{
\draw[gray,thick](v\i)--(v\j)node[pos=\pos,circle,draw=ink,fill=white,minimum size=5.5mm,inner sep=1pt,text=black]{\k};}
\end{tikzpicture}

\small Edges of $P$. The dashed edge is deleted. The central crossing is not a vertex.
\end{center}
Write $P'=P-01$. The map to $C$ with images $(0,0,4,3,2,1,4,1,0)$
is a homomorphism on $P'$. The cycle $1,2,3,4,7$ remains. Thus $P'$
is equivalent to $C$. Assigning the two symbols of each pair as colors gives a two-fold
coloring from five colors. A proper three-coloring of $P$
uses the pairs containing 0, those remaining that contain 1, and all
remaining pairs, which lie on three symbols. The retained pentagon
therefore forces
\[
 \chi_b(P)=\chi_b(P')=\lceil5b/2\rceil,\qquad N_2(P')=8 .
\]
\begin{lemma}\label{pent}
$\chi(C\vee P)=9$. Consequently $N_2(P)=9$.
\end{lemma}
\begin{proof}
The ordinary product coloring gives nine, and $C$ embeds into $P$.
Suppose eight rectangles suffice for $C\vee P$. Enlarge both factors
to maximal cells. In the first coordinate each is a chord. Order the
five chords cyclically so that consecutive chords meet. Their
multiplicities sum to eight. Each adjacent sum is at least three,
since it counts the rectangles at a vertex of $C$. Hence one sum is
four and the rest three. Solving gives $(2,1,2,1,2)$ up to rotation.
\newpage
\noindent In this order let $L,S,M,T,R$ be the unions of the corresponding
second factors. Thus $S,T$ are single maximal cells, while $L,M,R$
are unions of two each. Adjacent unions cover $V(P)$.
Write $U^c=V(P)\setminus U$. We have
\[
 L^c\subseteq S,\qquad M^c\subseteq S\cap T,\qquad R^c\subseteq T,
 \qquad L^c\cap R^c=\varnothing .
\]
For a maximal cell $S$, let $\mathcal D(S)$ consist of the inclusion-minimal
sets $(X\cup Y)^c\subseteq S$ with $X,Y$ maximal cells.
None is empty since $P$ needs three colors.

Here is the full calculation up to rotation. Rotate the rim by one and
cycle the labels $6,7,8$ in that order. Strings denote sets.
\begin{center}
\begin{tabular}{ccc}
\toprule
Representative $S$&Orbit size&$\mathcal D(S)$\\ \midrule
024&2&02,\ 04,\ 24\\
246&6&24\\
2567&3&25,\ 267,\ 567\\
678&1&678\\
\bottomrule
\end{tabular}
\end{center}
To see completeness, a maximal cell on the rim alone is an alternating
triple. With one added vertex, for example 6, maximality requires
meeting both other opposite pairs, yielding $246$ or $156$.
With two added vertices take both remaining rim vertices.
All three added vertices form the last cell. The last column is obtained
by crossing out the union of each pair of the twelve cells, discarding
remainders outside $S$ and strict supersets.

If $S=T$, the displayed family is pairwise intersecting. If $S\ne T$,
the requirement that $S\cap T$ contain a remainder leaves only
$024$ and $246$, up to order and rotation. Indeed a remainder containing
an opposite pair uniquely determines the cell with that pair, and
$678$ is itself maximal. A same-parity rim pair lies in the alternating
triple and one cell of the second row. In this last case every listed
remainder of $024$ meets $24$. Thus $L^c$ and $R^c$ always meet, a
contradiction.
\end{proof}

\paragraph{What remains to be gained.}
Deleting $01$ in $P$ saves one color against $C$. The general upper
bound is three, since removing the slice over vertex 0 and recoloring it
costs only $\chi(C)$ colors. To reach three, we will use a deletion
that would lower the chromatic number in one component and a second
component that keeps all multiple chromatic numbers fixed.
\newpage
\sect{Attaining the full cost of a slice}
Let $I_2$ be two nonadjacent vertices. Put
\[
 X=(3\cdot P)+K_2,\quad X'=(3\cdot P)+I_2,\quad
 Y=(3\cdot C)+K_2,\quad W=X\sqcup Y.
\]
Let $e$ be the edge of the displayed $K_2$ in $X$. Thus $W'=W-e=X'\sqcup Y$.
These graphs have 46 vertices. Under disjoint union $\chi_b$ takes the
maximum, since palettes may be reused. By additivity under joins,
\[
 \chi_b(W)=\chi_b(W')=3\lceil5b/2\rceil+2b.
\]
In particular $\chi(W)=\chi(W')=11$.

\begin{theorem}\label{slice}
$\chi(W\vee C)=33$ and $\chi(W'\vee C)=30$.
\end{theorem}
\begin{proof}
The $X$ block requires $3\cdot9+2\cdot3=33$ by Lemma~\ref{pent},
matching the product coloring. After deletion the $X'$ block requires
$3\cdot9+3=30$. The $Y$ block requires $3\cdot8+6=30$. A joint
cover must respect the second coordinates across both blocks.

Index the chords of $C$ by $Q_j=\{j,j+2\}$ modulo five. In $C\vee C$
use $Q_i\times Q_j$ for the following ordered pairs, obtained by
rotating the first factor of the Section 2 cover back one step:
\[
 (4,3),(4,4),(2,4),(2,2),(0,3),(3,1),(3,2),(1,0).
\]
Each axis has multiplicities $(1,1,2,2,2)$. For each singleton of $Y$
use $Q_0,Q_1,Q_2$ on the right. The 30 right factors now have counts
$(5,5,8,6,6)$. Group them into ten triples as follows:
\[
 \underbrace{012,\ 014,\ 034,\ 123,\ 234,\ 234,\ 234,\ 234}_{8},
 \quad 012,\ 012 .
\]
Each triple covers $C$. Color $X'$ with ten colors. For each color
class, add it to the left factors of one triple. All left factors
remain independent by disjointness of the components. Every row of
$X'$ is covered, proving the claim.
\end{proof}

For any graph $B$ the analogous mixed drop is at most $\chi(B)$ by
the slice argument. Here equality holds for $B=C$, so the supremum
$\rho_2$ defined in Section 3 is attained and equals one.
\newpage
\sect{The finite bound for squares}
\begin{lemma}\label{lift}
$N_2(W)=121$ and $N_2(W')=112$.
\end{lemma}
\begin{proof}
The $X$ square requires 121 colors by join additivity, since $N_2(P)=9$.
The ordinary product coloring attains this on $W$.
For $W'$ the $Y$ square costs $9\cdot8+12\cdot3+4=112$.
We lift its cover to all four component blocks.

Index the five summands of $Y$ from 0 to 4 with the pentagons first.
List the 25 ordered pairs of summands lexicographically, first index
slow. For two pentagons use the eight ordered pairs of Section 10 in
the printed order. For one pentagon use chords $0,1,2$ in that order
against the singleton. For two singletons use their unique rectangle.
Write the resulting 112 rectangles as $L_i\times R_i$.

Take any ten-color partition $X'=D_0\cup\cdots\cup D_9$. Replace
each rectangle by
\[
 (L_i\cup D_{\ell_i})\times(R_i\cup D_{r_i}).
\]
The following digits specify $\ell$ and $r$, continuing each on its
second line. Independence is automatic.
\begin{center}\small\ttfamily
L\quad 56156293664413932571596426441617000327535721288034647979\\
\phantom{L}\quad 85708956948272764880728830900513281745013152448399016239\\
R\quad 98287806600165917249372514343556241401071857658997389224\\
\phantom{L}\quad 06339151094354096120723645887783628925608147337236148905\\
\end{center}
The digit pairs contain all 100 ordered pairs. For each digit $a$,
$\bigcup_{\ell_i=a}R_i=\bigcup_{r_i=a}L_i=V(Y)$. These two finite
checks give the $X'$ square and the two mixed blocks respectively.
The companion verifier also tests every ordered vertex pair directly.
\end{proof}

\paragraph{Square bounds in Theorem~\ref{main}.}
For $q\ge11$ we claim
\[
 9+6\lfloor(q-11)/3\rfloor\le D_2(q)\le2q-1.
\]
\begin{proof}
Join $W$ with $k$ pentagons and $t$ singletons, omitting empty groups.
Take $q=11+3k+t$, $0\le t<3$. Delete $e$ in $W$.
Join additivity preserves equality of every $\chi_b$.
The $W$ square saves nine, the $2k$ ordered mixed pairs with a pentagon
save three each and pairs with a singleton save zero. This gives $9+6k$.
Writing $9+6k=2q-13-2t$ and applying Section 2 gives
$1\le 2q-D_2(q)\le17$.
\end{proof}
\newpage
\sect{Saving eight colors against two pentagons}
Write $T=C\vee C$. The same edge of $W$ attains the slice bound
against both $C$ and $T$. The second assertion needs a common palette.
\begin{theorem}\label{double}
$\chi(W\vee T)=85$ and $\chi(W'\vee T)=77$.
\end{theorem}
\begin{proof}
At each vertex of the last pentagon a rectangle cover of $P\vee T$
restricts to a cover of $P\vee C$. Each rectangle meets at most two
such slices, so it takes at least $\lceil5\cdot9/2\rceil=23$ rectangles.
Likewise $C\vee T$ needs at least $20$ by Section 2.

Here is a certificate with the right factors kept in order by type.
In each of the first six lines read triples $abc$ with right factor
$Q_b\times Q_c$, where $Q_j=\{j,j+2\}$ modulo five. In lines 1--3
the left factor is cell $a$ of $P$, indexed from 0 through B in hexadecimal:
\[
024,\ 027,\ 048,\ 135,\ 138,\ 156,\ 246,\ 357,\ 678,\ 0378,\ 1468,\ 2567 .
\]
Lines 4--6 use left factor $Q_a$ in $C$. The final line lists
pairs $bc$ for a cover of $T$.
{\small
\begin{verbatim}
B00200303004304010A13713214314A21921922A22B23A31131B32432440B41B42243
101A01203B03304910610911312320222B22923330331631932632543043544044944
B00900104A04310111A11112021721322022A23A32933633533734940640343744A44
000400301404310311411212221222322123132133233034440043044144
300403004404310410211314220221321122131132232033042043143444
400003004104112113213014221222322123330331431232040440341444
0103102231324344
\end{verbatim}
}
For each of the first six lines the union of its boxes has size
$225,225,225,125,125,125$, respectively. These counts can be checked
by inserting $(u,b+i,c+j)$ for each left vertex $u$ and $i,j\in\{0,2\}$
with the last two coordinates reduced modulo five. The last line
covers all 25 pairs.

Use the first three lines on the three copies in $X$ and the last
line on each endpoint separately. This gives $3\cdot23+16=85$,
optimal by join additivity. In $X'$ the two endpoints share one
copy of the last line, giving the exact cost $77$.

To include $Y$, the multiset of suffixes $bc$ in lines 1--3 equals
that in lines 4--6 plus the last line plus one pair $23$.
Match equal suffixes, taking unions of left cells across components.
This covers the three pentagons and one singleton of $Y$. Match the
other singleton to the common endpoint cover of $X'$. The extra
pair needs no partner. Adding the deleted slice back costs at most
eight, proving both equalities.
\end{proof}
\newpage
\sect{Finite cube bounds from pentagons}
\begin{corollary}
For partners $B=(k\cdot C)+K_t$ with $k,t\ge0$ and $3k+t>0$,
the maximum of $d_3(A,e;B)$ over admissible pairs is $8k^2+6kt$.
The best normalized ratio in this family is $9/10$.
\end{corollary}
\begin{proof}
Omit empty summands. In the two partner positions the $k^2$ ordered
pentagon pairs cost at most eight each in the drop, and the $2kt$
mixed pairs at most three each. Singleton pairs give zero by
admissibility. Theorems~\ref{slice} and~\ref{double} attain all bounds
simultaneously. With $p=3k/(3k+t)$ the ratio is
\[
 2p(1-p)+\tfrac89p^2=\tfrac9{10}-\tfrac{10}9(p-\tfrac9{10})^2 .
\]
Equality holds for $k=3,t=1$.
\end{proof}

For $q=11+3k+t$, use $W+(k\cdot C)+K_t$. Counting terms with one
$W$, then two $W$ factors and a singleton (Lemma~\ref{lift}), gives
\[
 D_3(q)\ge24k^2+18kt+27t .
\]
For $m=q-11\ge5$, take $k$ nearest to $3m/10$ with ties rounded
down. Then $3k\le m$ (check $5\le m<15$ directly), and the first
two terms give $27m^2/10-30(k-3m/10)^2\ge27m^2/10-15/2$.

\paragraph{One finite construction in higher powers.}
For $h=n-1\ge2$ the same partners give, for every $0<p<1$,
\[
 \rho_n\ge hp(1-p)^{h-1}+\tfrac89\binom h2 p^2(1-p)^{h-2}.
\]
Keep tuples with exactly one or two pentagons and use density of
the attainable fractions. At $p=1/h$ this gives
$\tfrac{13}9(1-1/h)^{h-1}$, improving the one-pentagon bound.
The general theorem already gives the supremum. The point here is
that $W$ is fixed and has only 46 vertices. Sections 14--16 give a
finite partner attaining the full ratio for cubes.
\newpage
\sect{Matching palettes for the Petersen subgraph}
Take $T=P\vee P$ and write $L(G)=\chi(G\vee T)$. By Lemma~\ref{pent},
$L(K_1)=9$. A palette records, with multiplicity, the right cells
in a rectangle cover of $G\vee T$. Enlarge each right cell to a
product of maximal cells of $P$. Equal palettes allow reuse across
disjoint components by taking unions on the left.

\begin{lemma}\label{match}
Suppose $L(F)>L(H_i)$ for a finite nonempty list of graphs $H_i$.
There are positive integers $r,m$ such that an optimal palette for
$(r\cdot F)+K_m$ works also for each $(r\cdot H_i)+K_{m+1}$.
\end{lemma}
\begin{proof}
Rotate the rim of $P$ by one, rotating $678$ correspondingly.
Section 12 gives cell labels. The orbits are
$\{0,3\},\{1,2,4,5,6,7\},\{8\},\{9,10,11\}$.
The covers $(0,3,8),(0,4,11),(1,7,10),(9,10,11)$ have orbit counts
\[
 M=\begin{pmatrix}2&0&1&0\\1&1&0&1\\0&2&0&1\\0&0&0&3\end{pmatrix},
 \qquad \det M=6.
\]
Thus the sixteen rows of $D=M\otimes M$ form a rational basis of
the counts by orbit pair. Each row is a nine-cell cover of $T$,
so can be assigned to a singleton joined to a graph.

Take nine copies of an optimal cover for $F$, with count vector $x$.
For each $i$ take nine copies of an optimal cover for $H_i$ and one
nine-cell cover for an extra singleton. Pad to the same length as
$x$ with arbitrary right cells having empty left side, giving $y_i$.
Write $y_i-x=z_iD$. Since all row sums are nine, $z_i$ sums to zero.
Choose a common nonnegative integral row $w$ so large that
$w-36z_i$ is nonnegative for every $i$. These rows are integral
since $36D^{-1}$ is integral. Now
\[
 36x+wD=36y_i+(w-36z_i)D .
\]
Both sides add the same number of singleton covers. Take all 36
independent pairs of rotations on both sides, using fresh joined
copies. Counts become uniform within each orbit pair, hence the
actual palettes agree. This yields $r=9\cdot36^2$ and
$m=36\sum_j w_j$. Keep just one of the extra singletons on the
right, restricting its left sets accordingly. The left-hand cover
is optimal by join additivity.
\end{proof}
\newpage
\sect{Separating the multiple coloring demands}
Let $U$ be the graph on triples of a seven-element set, adjacent
when disjoint. We need only the bounds
\[
 23\le L(C)\le25,\qquad L(U)\ge22 .
\]
For $C$, counting the five slices gives $2L(C)\ge45$. For the upper
bound read triples $abc$ as $Q_a$ times cells $b,c$ from Section 12.
The union has size $405$, checked by the insertion rule of Section 12
using the two listed cells in the last positions.
{\footnotesize
\begin{verbatim}
00913113A39A4B136A05424B2420B20264433774213110304BA3A909342A3AB2031030BB4B7
\end{verbatim}
}

\paragraph{An elementary bound for $U$.}
Every independent set has size at most 15, with equality only for
all triples containing one fixed symbol. To see this let $A$ be the
adjacency matrix of $U$ and let $f_S(X)$ indicate $S\subseteq X$.
For $|S|=j\le3$,
\[
 Af_S=(4-j)\sum_{R\subseteq S}(-1)^{|R|}f_R .
\]
The spans up to degree $j$ are nested and exhaust all functions.
On the successive orthogonal differences the symmetric matrix acts
by $4,-3,2,-1$, respectively. For an independent set indicator $f$
of mean $a$, splitting off the constant yields
$0=f^\top Af/35\ge4a^2-3a(1-a)$. Thus $a\le3/7$.
Equality forces $f$ to be a constant plus a sum of symbol weights.
Swapping one symbol shows all weight differences are $0,\pm1$.
If both weight levels occur twice or more, two swaps in the same
direction give a forbidden difference of two. Hence one symbol is
exceptional, and the mean selects its star.

Counting 35 slices gives $15L(U)\ge35\cdot9$. At equality all 21
left cells are stars. At each vertex of $T$, the active stars must
use at least five distinct centers, or a triple avoids them. But
each right cell has size at most 16 and $21\cdot16<5\cdot81$.

\paragraph{Odd demands.}
The triples give $\chi_3(U)\le7$. Remove two designated symbols
from each triple. If three remain drop the least, and if one remains
add the least missing symbol among the five. Disjoint triples stay
disjoint, since in the one-symbol case the other triple drops its
least element. Thus $\chi_2(U)\le5$. For $b=3,5,7$ the costs are at
most $7,12,17$. Adding six demands costs at most 14, so
$7\chi_b(U)\le17b$ for every odd $b\ge3$.
\newpage
\sect{Attainment for cubes and the linear deficit}
\begin{theorem}
The supremum $\rho_3=1$ is attained with partner $P$. In particular
$3q^2-D_3(q)=\Theta(q)$.
\end{theorem}
\begin{proof}
Start with $F=K_3+(2\cdot C)+(7\cdot U)$. Make three graphs $H_i$
by performing just one replacement in each row below.
\begin{center}
\begin{tabular}{llll}
\toprule
Demand & Remove & Insert & Lower bound on $L(F)-L(H_i)$\\
\midrule
$b=1$ & $K_3$ & $C$ & $27-25=2$\\
$b$ even & $2\cdot C$ & $K_5$ & $2\cdot23-45=1$\\
$b\ge3$ odd & $7\cdot U$ & $K_{17}$ & $7\cdot22-153=1$\\
\bottomrule
\end{tabular}
\end{center}
In each row $\chi_b(H_i)\ge\chi_b(F)$ for the indicated demands,
by the pentagon formula and Section 15. All three losses are strict
by join additivity. Apply Lemma~\ref{match} and put
\[
 Z=(r\cdot F)+K_m,\quad X=Z+K_2,\quad
 Y_i=(r\cdot H_i)+K_{m+2},\qquad
 A=X\sqcup\bigsqcup_i Y_i .
\]
Delete the displayed edge $e$ of $K_2$ in $X$. For every $b$ at
least one unchanged component already matches or exceeds $\chi_b(X)$,
so the maximum is unchanged. This proves admissibility.

The block $X$ forces $L(A)\ge L(Z)+18$. After deletion the block
$Z+I_2$ costs $L(Z)+9$. Use the lemma's common palette on $Z$ and
all $(r\cdot H_i)+K_{m+1}$, then share nine new colors across the
pair in $I_2$ and the last singleton of each $Y_i$. Therefore
$L(A-e)=L(Z)+9$. Restoring one slice costs at most nine, so the
drop is exactly nine. Division by $\chi(P)^2=9$ gives the claim.

Finally, with $a=\chi(A)$ and $q\ge a$, the construction of
Theorem~\ref{limit} gives
\[
 27\left\lfloor(q-a)/3\right\rfloor^2\le D_3(q)\le3q^2-3q+1 .
\]
Section 2 gives the upper bound. For $q\ge a+2$ the lower bound
is at least $3(q-a-2)^2$. Thus
\[
 3q-1\le 3q^2-D_3(q)\le6(a+2)q .
\]
\end{proof}
\newpage
\sect{Scope and reproducibility}
\paragraph{Fixed graph, growing block length.}
For the nine-vertex graph $P$ of Section 9 and $t\ge1$, joining $P$
to $K_t$ gives
\[
 \Delta_n(P+K_t,01)\ge\binom n2 t^{n-2}.
\]
Indeed the terms with exactly two $P$ coordinates contribute one each
by Lemma~\ref{pent} and the pentagon retraction after deletion.
This is an absolute drop in colors, compatible with equal limiting
roots $t+5/2$.

\paragraph{Verification and scope.}
The companion verifier reconstructs both chord covers, enumerates the
maximal cells in Section 9, and tests the obstruction independently by
propagating unions of cells around the five chords. It checks all
$46\cdot5$ and $46^2$ ordered pairs after deletion. A further check expands Section 12 into 77 boxes and verifies all $46\cdot25$ triples. The square limit
also follows directly from Section 10 by retaining just the $6k$ mixed
gain, independently of the digit certificate. The verifier checks the 25 boxes, the orbit calculation and the maximum independent sets of $U$. A second implementation checks the cubic inputs and samples the inequalities of Sections 5--6. The general proof is analytic. The optimal bounded
correction to $2q$ remains open here.

\paragraph{Open questions.}
How large is $nq^{n-1}-D_n(q)$ for fixed $n\ge4$? Section 2 gives a lower bound of $\binom n2 q^{n-2}+O_n(q^{n-3})$ for the deficit. A finite admissible pair and partner
attaining the mixed supremum would give the matching upper bound
by Theorem~\ref{limit}. Even for cubes the optimal linear correction
is undetermined.

\end{document}